\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Eight witnesses over localised real quadratic orders},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Eight witnesses over localised real quadratic orders}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We obtain eight existential witnesses over subrings of the
integers of a real quadratic field with finitely many rational
primes inverted. We use the specific mixed construction of Sun
and Xie and the stated local properties of its equations.
A definite ternary form tests a sign and excludes poles at
both places over each split prime.
Two further coordinates recover ordinary integers, and one
translation separates five algebraic roots.
When every allowed prime splits, the same polynomial works
for all unital subrings and every affirmative instance has
ordinary integer witnesses.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
proved the representation theorem over the integers.
Sun and Xie~\cite{SX} give a five-integer representation.

Sun~\cite{SunQuad} studied integer equations over quadratic
rings of integers. Here denominators are allowed at finitely
many primes.
\begin{definition}
For a real quadratic field \(F\) and a finite set of rational
primes \(S\), let \(A_S=\mathcal O_F[S^{-1}]\). A witness is
one variable quantified over the chosen unital subring of
\(A_S\). The ordinary integer input is free.
\end{definition}
Adding the four extra variables in the real quadratic
application of~\cite[\S422]{Full56} would give nine.
The improvement here uses the intermediate equations of
\cite[Proposition 9.3]{SX} and the detailed local construction
of~\cite[\S\S24--25]{Full56}.
In particular the argument does not assert a general
conversion from five variables to eight.

\begin{restated}{th:fields77}
Let \(F\) be a real quadratic field and \(S\) a finite set
of rational primes. Use the mixed construction of
\cite[Proposition~9.3]{SX} as specified in
Section~25 of~\cite{Full56}. If every member of \(S\) splits
in \(F\), then for each computably enumerable
\(\mathcal A\subseteq\mathbb N\) one can effectively construct
an integer polynomial \(P(e,\mathbf x)\) in one parameter and
eight witnesses such that
\[
 e\in\mathcal A
 \quad\Longleftrightarrow\quad
 \exists\mathbf x\in R^8\quad P(e,\mathbf x)=0
 \qquad(e\in\mathbb N)
\]
simultaneously for every unital subring
\(R\subseteq\mathcal O_F[S^{-1}]\).
All positive instances admit witnesses in \(\Z^8\).
For arbitrary finite \(S\), the bound of eight also holds
for each such \(R\). Two polynomials suffice, the choice
depending only on whether at least one nonsplit member of \(S\)
is invertible in \(R\). In the affirmative case seven witnesses
suffice, using the input theorem of
Theorem~394.1 of~\cite{Full56}(iii).
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=1.4em]
 {z_1,z_2,z_3}\arrow[r]&{v,X}\arrow[r]&{a,b}\arrow[r]&t
\end{tikzcd}
\caption{The eight witnesses. Three come from the mixed
equations, two recover rationality, two belong to the
definite form and the last one separates the roots.}
\end{figure}
\section[Eight witnesses in real quadratic fields]{Eight witnesses over localised real quadratic orders}
\label{sec:fields77}

The comparison in Corollary~422.4 of~\cite{Full56} starts with a
five-variable integer representation. Over a real quadratic
field we can instead use the three parameters of the mixed
construction before testing the sign. At a split prime the
rational quaternion test applies separately at both places.
This lets the same ternary form check the sign, the poles of
the original parameters and the poles of two further variables
used to recover rationality.

\begin{theorem}\label{th:fields77}
Let \(F\) be a real quadratic field and \(S\) a finite set
of rational primes. Use the mixed construction of
\cite[Proposition~9.3]{SX} as specified in
Section~25 of~\cite{Full56}. If every member of \(S\) splits
in \(F\), then for each computably enumerable
\(\mathcal A\subseteq\mathbb N\) one can effectively construct
an integer polynomial \(P(e,\mathbf x)\) in one parameter and
eight witnesses such that
\[
 e\in\mathcal A
 \quad\Longleftrightarrow\quad
 \exists\mathbf x\in R^8\quad P(e,\mathbf x)=0
 \qquad(e\in\mathbb N)
\]
simultaneously for every unital subring
\(R\subseteq\mathcal O_F[S^{-1}]\).
All positive instances admit witnesses in \(\Z^8\).
For arbitrary finite \(S\), the bound of eight also holds
for each such \(R\). Two polynomials suffice, the choice
depending only on whether at least one nonsplit member of \(S\)
is invertible in \(R\). In the affirmative case seven witnesses
suffice, using the input theorem of
Theorem~394.1 of~\cite{Full56}(iii).
\end{theorem}

For example, \(11\) and \(19\) both split in \(\Q(\sqrt5)\).
The first assertion gives one polynomial for all subrings of
\(\mathcal O_{\Q(\sqrt5)}[1/209]\), including those allowing
poles at only one of the two places above eleven. If we also
allow poles above the inert prime two, the second assertion
distinguishes the rings containing \(1/2\). We make no
uniformity claim across this distinction. On the ring of
integers itself Corollary~20.3 of~\cite{Full56} already gives seven
witnesses on the five-integer input theorem.

\subsection{The sign and the two additional coordinates}

First suppose that every member of \(S\) splits. We may
enlarge \(S\) by split primes to be nonempty and of odd
cardinality. Such primes exist by Dirichlet's theorem, for
instance among primes congruent to one modulo the discriminant.
Use \(T=S\) in Sections~24 of~\cite{Full56} and~25 of~\cite{Full56}.
Write \(p_*=\prod_{p\in S}p\) and
\(A_S=\mathcal O_F[S^{-1}]\).

We give the construction for a chart as in
Definition~24.1 of~\cite{Full56}, allowing any fixed positive
number \(m\) of parameters \(z\) in place of three. Assume
the two monic equations for \(Y,W\) are quadratic, and use
the two additional hypotheses below.
\begin{enumerate}
\item At every input \(e\in\mathbb N\) and \(z\in A_S^m\),
the denominator \(\Pi\) of \(\tau=\Omega/\Pi\) is nonzero
on every complex branch.
\item At every \(p\in S\), for all \(z,Y,W\) over \(\Q_p\)
satisfying the two equations at \(e\), the expression
\(\alpha+1=U-J^2\) satisfies \(v_p(U)\ge-2r+2\) with a
fixed \(r\ge1\).
\end{enumerate}
Chart success still means \(z,Y,W,\tau\) are ordinary
integers and \(\alpha\ge0\). We shall use \(m+5\) witnesses.

For two further parameters \(v,X\) take
\[
 \begin{aligned}
 n&=m+3,\qquad \mathbf b=(z,v,X,\tau),&
 g&=\sum_{i=1}^n p_*^{i-1} b_i^{2n},\\
 G&=1+p_*g^4,&
 D_0&=1-p_*^{10r+4}(\alpha+1)^5,\\
 \mathcal V&=C_0+p_*^4G^2D_0 .
 \end{aligned}
\]
Here \(C_0\) is the positive nonsquare unit at the primes
of \(S\) chosen in~\cite[(34)]{Full56}.
We use the finite list of negative definite forms
\(Q\) in Lemma~24.3 of~\cite{Full56}. Suppose that
\(z,Y,W,v,X\in A_S\), with the tuple interpretation for
\(z\), and that \(\mathcal V\) is represented over \(F\)
by one of these forms. Then every entry of \(\mathbf b\)
is integral above \(S\).

Indeed at each place over \(p\in S\) the completion is
\(\Q_p\). If \(v_p(J)\ge-r\), then \(D_0\) is one
modulo \(p^4\). Otherwise \(-(\alpha+1)=J^2(1-U/J^2)\)
is a square, since \(v_p(U/J^2)\ge4\). In the latter case
\(D_0-1\) is a square of valuation at most \(-6\).
Thus \(D_0\) is a nonzero square of valuation at most
zero in both cases, also at two. Any pole of \(\mathbf b\)
gives \(v_p(g)\le -n-1\) by the distinct orders modulo
\(2n\). The term \(p_*^4G^2D_0\) is then a square of
valuation at most \(4+2(1-4(n+1))\). Adding \(C_0\)
leaves a nonzero square, contradicting the local exclusion
in Lemma~24.3 of~\cite{Full56}.

On a successful integer branch, for any ordinary integers
\(v,X\), the number \(\mathcal V\) is a negative integer
in the class of \(C_0\) at each \(p\in S\), exactly as in
Lemma~24.4 of~\cite{Full56}. It therefore has an integer
representation by some \(Q\) on the list.

\subsection{Recovering the coordinates and the quotient}

Put \(j=m+2\) and take the digits \(\mathbf z=(z,Y,W)\)
of length \(j\). Use the real quadratic Pell coefficient
\(E\) of Section~19 of~\cite{Full56} for \(F\). Set
\[
 \begin{aligned}
 M&=256\left(1+\sum_{i=1}^j\mathbf z_i^2\right)^2,&
 Z&=Mv,\qquad H=Z^2,\\
 q&=1+4\sum_{i=1}^j\mathbf z_iH^{i-1}-4XH^j,&
 R_1^2&=1+EH,\qquad R_2^2=1+EHq^2.
 \end{aligned}
\]
The two new monic roots \(R_1,R_2\) will be hidden together
with the two original roots. To force a nonzero \(Z\)
and retain the original quotient use
\[
       I(T)=(T^3-2)(T^3-5)(T^3-10)(T^3-20).
\]
This polynomial has no root in any extension of \(\Q\)
of degree a power of two, since the four cubics are
irreducible. It has a root modulo every positive integer.
At two and five use the factors with constants five and
two, respectively. At three use \(4^3-10=54\), of
order three, while the derivative has order one.
At every other prime the units modulo cubes in the residue
field have order one or three. If two and five are both
nontrivial classes, either \(10\) or \(20\) is trivial.
Simple lifting at these primes and the Chinese remainder
theorem finish the assertion.

For \(Q(a,b,c)=q_3c^2+Q_1(a,b)c+Q_0(a,b)\)
use an integer polynomial \(D'\) that is a high enough
power of \(D(e)\Pi\) to make \((D')^2\mathcal V\)
an integer polynomial. It is nonzero everywhere under
consideration. Introduce one more hidden root \(R_3\)
by
\[
 R_3^2+D'Q_1(a,b)R_3+
                  (D')^2 q_3(Q_0(a,b)-\mathcal V)=0 .
\]
Here \(q_3\ne0\) by definiteness. This equation says
\(Q(a,b,R_3/(q_3D'))=\mathcal V\).

Use just the parameters \(z,v,X,a,b,t\) in the final
equation, besides \(e\). For a translation polynomial \(L\)
in \(e,z,v,X,a,b\) take the determinant of multiplication
by
\begin{equation}\label{eq:packing77}
 \Pi^{12}\left(
 Z\left(t-\sum_{\nu=1}^5 L^\nu r_\nu\right)-I(X+\tau)
                 \right),\qquad
 (r_1,\ldots,r_5)=(Y,W,R_1,R_2,R_3)
\end{equation}
in the free algebra defined by the five successive monic
equations. Expand the expression before taking the
determinant, so it has integer polynomial coefficients.
Take the product over the list of forms. A zero at a
specialisation gives a complex branch on which the displayed
element vanishes, since a nonunit lies in a maximal ideal
of the specialised finite algebra. Conversely such a
branch gives a zero, even if some monic equations have
multiple roots.

On this branch \(Z\ne0\). Otherwise \(X+\tau\) would
be a root of \(I\) in \(F(Y,W)\), a field of degree
a power of two over \(\Q\). Consequently
\begin{equation}\label{eq:sum77}
            t=\sum_{\nu=1}^5 L^\nu r_\nu+I(X+\tau)/Z .
\end{equation}
Take the height polynomial of~\cite[(1216)]{Full56} with
degree bound two on the field of the visible parameters.
Choose its constant as follows. Write
\[
        H_*=1+\sum_{\xi\in(e,z,v,X,a,b)} h_0(\xi)
\]
with the tuple \(z\) expanded and \(h_0\) the absolute
logarithmic height. Each of the five roots and the last
fraction in~\eqref{eq:sum77} has height at most
\(c_*H_*\) for an effective constant independent of
\(L,t\). This follows by successively bounding the heights
of monic roots in terms of the coefficient heights and
then applying the height inequalities for sums, products
and inverses of nonzero elements. If a conjugate over
\(F\) changes any root, subtraction gives a nonzero
polynomial equation of degree at most five in \(L\),
whose coefficients have heights at most \(2c_*H_*+\log2\).
Indeed the highest changed root gives a nonzero coefficient.
Dividing by that coefficient and applying the monic root
bound gives \(h_0(L)\le c' H_*\) for an effective \(c'\)
independent of \(L,t\). Use a constant larger than \(c'\)
in~\cite[(1216)]{Full56}, taking a maximum over the finite
list. All five roots therefore belong to \(F\), and to
\(A_S\) by monicity.

Now \(I(X+\tau)/Z\) belongs to \(A_S\). A pole of \(\tau\)
outside \(S\) would make the numerator have negative
order by monicity of \(I\), while \(Z\) is integral there.
Thus \(\tau\in A_S\). The equation for \(R_3\) gives
the representation over \(F\) used in the first subsection.
All of \(z,v,X,\tau\) are consequently in \(\mathcal O_F\),
and so are \(Y,W,R_1,R_2\) by their monic equations.
No such assertion about \(R_3\) is needed. In particular \(Z\) is now a
nonzero algebraic integer and \(M\mid Z\).
Lemma~19.1 of~\cite{Full56} gives \(H\in\Z\). At the two
real embeddings \(\iota\), each image of \(M\) is at least
\(256\), and at each particular embedding it also dominates
\(256|\iota(\mathbf z_i)|^2\) for every \(i\). Hence
\[
  |H|=|\operatorname{Norm}_{F/\Q}(Z)|
       \ge|\operatorname{Norm}_{F/\Q}(M)|
       \ge256\max_{i,\iota}|\iota(\mathbf z_i)|^2.
\]
Lemma~19.3 of~\cite{Full56} makes every digit an ordinary
integer. Thus \(\tau\) is rational and integral, and the
chart makes \(\alpha\) an integer. If \(\alpha<0\), then
\(D_0\ge1\) and \(\mathcal V\) is positive at both real
embeddings, contradicting negative definiteness. This
proves chart success.

Conversely take a successful integer branch. Choose an
ordinary positive Pell ordinate \(Z\) divisible by \(4M\),
and put \(v=Z/M\). Choose \(X_0\) with
\(I(X_0+\tau)\equiv0\bmod Z\) and then \(X\equiv X_0\bmod Z\)
by Lemma~19.4 of~\cite{Full56}. Thus \(R_1,R_2\) can be
taken in \(\Z\). The integer representation of \(\mathcal V\)
supplies \(a,b,c\), whence \(R_3=q_3D'c\) is integral.
Equation~\eqref{eq:sum77} supplies an ordinary integer
\(t\). This finishes the construction with \(m+5\) witnesses.

\subsection{The source and the remaining rings}

\begin{proof}[Proof of Theorem~\ref{th:fields77}]
For \(m=3\) use the charts of Section~25 of~\cite{Full56}.
We check both additional hypotheses. In Lemma~25.2 of~\cite{Full56}
take a further split prime \(q'>3\) outside \(S\).
Require \(A_{\rm seed}\equiv2b-1\bmod q'\), where \(b\)
is a nonzero nonsquare modulo \(q'\). In the fixed multiples
for \(B_0,M,K_{\rm base}\) there include \(q'\) as well,
so this prescription holds for every \(A(e)\). Thus
\((A(e)+1)/2\) is not a square in \(F\), by reduction
at either place over \(q'\). The proof of
Lemma~25.1 of~\cite{Full56} now works for \(h\in F\):
the even Chebyshev polynomial in \(Y\) belongs to \(F\)
since \(Y^2\in F\), and both choices of \(Y\) are real
at any real embedding. Thus no parent ordinate vanishes.
The even half-traces are positive and the remaining
denominators are nonzero by that same section. This proves
the first hypothesis even before the roots descend.

For the second, the proof of Lemma~25.3 of~\cite{Full56}
is place by place. At an odd \(p\in S\) a pole of
\(u=V(e)h\) is impossible since \(\Delta\) is a nonsquare
unit. At two its order is at least \(-a/2\) for the even
exponent \(a\) in Lemma~25.2 of~\cite{Full56}, by parity in
\(Y^2=1+\Delta u^2\). In each case \(Y\) is integral.
The parent half-traces are integral by their polynomial
expressions there and the bound for \(H\) in that lemma
is unchanged. This gives the required bound on the
original \(U=1+(H-H_\star(e))B^2\). Multiplication over
the finitely many charts gives the first assertion.

Finally suppose \(S\) is arbitrary. If some nonsplit
\(p_0\in S\) has \(1/p_0\in R\), use the seven witnesses
of Theorem~394.1 of~\cite{Full56}(iii). Its conditions can be
met here. Prescribe \(-D\) a square unit at \(p_0\);
at each other nonsplit prime do the same, and at each
split prime prescribe \(v_p(D)=1\). These are simultaneous
conditions on a positive integer \(D\), using residue one
modulo eight for a dyadic square unit. All ramification
indices divide two. Take the product of the seven-variable
polynomials over all nonsplit \(p_0\in S\). Each factor is
sound in the largest ring \(A_S\), hence also in every
subring. If any \(1/p_0\) belongs to \(R\), the corresponding
factor supplies the required solutions. One may pad by an
unused variable.

Otherwise no element of \(R\) has a pole above a nonsplit
prime \(p\in S\). Indeed if one did, both of its conjugates
would have negative order at the unique place over \(p\).
The primitive integer minimal polynomial would reduce
modulo \(p\) to a nonzero constant, as is seen by dividing
by its constant term and writing it as the product of
\(1-T/\xi\) over the conjugates \(\xi\). Evaluating at
the element gives a nonzero integer prime to \(p\) in
\(pR\), hence \(1\in pR\) by B\'ezout. This contradicts
the assumption. We can therefore delete the nonsplit
primes and apply the first assertion.
\end{proof}

The eight-witness result uses the explicit sign and local
bounds from the mixed construction. It gives no reduction
to eight from the abstract five-integer representation
alone. The definite forms also explain why the argument
does not give the same improvement in quartic CM fields.

\begin{example}
For the congruence choosing \(X\), the base \(A=9\)
gives \(E=80\) and \(D_4(9)=5796\). At this even
ordinate, with \(\tau=7\), one may take \(X_0=27\).
Indeed \(34^3-10=39294\) is divisible by \(9\),
and \(34^3-20=39284\) is divisible by
\(4\cdot7\cdot23\). Thus \(5796\mid I(34)\).
This illustrates the quotient congruence separately from
the multiplier \(M\). For the digits \(1,-2,3,4,-5\)
the multiplier is \(802816\), and the Pell matrix to
power \(3670016\) is the identity modulo \(4M\).
The file \path{checks/check_fields77.py} checks these
values, the cubic factors at small primes, a quotient
lift and the local order estimates.
\end{example}

\begin{example}\label{ex:failure77}
The polynomial for the split primes need not stay sound when
an additional prime is inverted, even for a chart satisfying
all the stated local hypotheses. Take \(F=\Q(\sqrt{17})\),
where two splits and three is inert. Use only \(S=\{2\}\)
in the construction, take \(C_0=5,\ r=1,\ Y^2=W^2=1\),
and set \(U=1,\ J=0,\ \tau=1/3\). This chart never succeeds
since \(\tau\notin\Z\).

Nevertheless the constructed polynomial has witnesses in
\(\Z[1/3]\). Choose \(z\) integral, \(Y=W=1\), and \(Z,v\)
as in the converse argument. Modulo the prime-to-three part
of \(Z\) we can choose \(X_0\) so \(I(X_0+1/3)=0\), and
then use the same Pell lift modulo the whole of \(Z\).
This gives \(I(X+1/3)/Z\in\Z[1/3]\).
Now \(\mathcal V=5+16G^2(1-2^{14})<0\) since \(G\ge1\).
It belongs to \(\Z[1/3]\) and is five modulo eight there.
Multiplication by a large even power of three gives a negative
integer nonsquare at two. Lemma~24.3 of~\cite{Full56} supplies
an integral representation, which scales back to one over
\(\Z[1/3]\). The formulas for \(R_3,t\) give witnesses in
that ring. This example concerns general charts. It does
not give a false positive for the particular mixed equations
of Sun and Xie.
\end{example}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}